\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{184D63}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Reversing a ground-state bond by distant perturbations in the Gaussian Edwards-Anderson model},
pdfauthor={Yan Ru Pei},
pdfkeywords={spin glasses, Edwards-Anderson model, ground states, critical droplets, optimal transport}}
\newcommand{\Z}{\mathbb Z}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\title{\bfseries Reversing a ground-state bond by distant\\perturbations in the Gaussian Edwards--Anderson model}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\newcommand{\releaseDOI}{\\[2pt]\small\href{https://doi.org/10.5281/zenodo.25768670}{\nolinkurl{https://doi.org/10.5281/zenodo.25768670}}}
\date{December 29, 2026\releaseDOI}
\begin{document}
\maketitle
\begin{abstract}
How often can a change in distant couplings reverse the ground-state spin product on a fixed edge? We consider the zero-field Gaussian Edwards--Anderson model on periodic boxes in dimension \(d\ge 2\). We couple two disorders with the same independent standard Gaussian law. Their total Euclidean distance must stay below a vanishing budget, and they must agree both inside a growing cube about the edge and outside a larger cube. For explicit scales we prove that the optimal reversal probability tends to \(2\,\mathbb E\min(\theta,1-\theta)\), where \(\theta\) is the conditional probability of a positive product in the stationary ground-state pair distribution. We obtain the coupling from a variance bound for changes of boundary conditions. If this distribution supports multiple pairs, one distant perturbation can reverse both products of two disagreeing samples while preserving their respective exterior excitation data. In that case the expected number of edges sharing the entire critical contour of the fixed edge diverges even when we count only in a prescribed interval of small positive flexibilities. Whether the limiting reversal probability is positive in dimension three remains open.
\end{abstract}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\R}{\mathbb R}
\newcommand{\A}{\mathcal A}
\newcommand{\eps}{\varepsilon}

\section{The cost of reversing one bond}

Fix two neighboring sites. How often can we change whether their spins
align in the ground state by altering the couplings far away? We ask
for the largest probability of \emph{reversal} under a coupling of two
copies of the disorder. Both copies must have exactly the original law.
A perturbation confined to an annulus can attain the limiting optimum
even as its total Euclidean norm goes to zero.

The question is motivated by
\href{https://openrsi.foundation/openrsi-physics/\#commons/p/PC-008530}{Physics Commons problem PC-008530}~\cite{PC}.
It asks how many ground-state pairs the periodic metastate supports in
dimension three. We treat the standard Gaussian case. Our answer to the
transport question gives a criterion for multiplicity and a constraint
on the geometry of excitations if multiplicity holds.

\subsection{Model and limiting law}

Fix \(d\ge 2\) and let \(J\) consist of independent standard Gaussians,
one per nearest-neighbor edge. The spins are \(\sigma_x\in\{-1,1\}\).
On the torus \((\Z/M\Z)^d\) we maximize the negative of the zero-field
Hamiltonian,
\[
   \sum_f J_f X_f(\sigma),\qquad X_{xy}(\sigma)=\sigma_x\sigma_y .
\]
The maximizing product vector \(X^M(J)\) is almost surely unique, since
ties between different vectors lie on a finite union of hyperplanes.
It determines a spin pair \(\{\sigma,-\sigma\}\) by connectedness. We
use the edge \(e=(0,\mathbf e_1)\), with \(\mathbf e_1\) the first
coordinate vector.

On \(\Z^d\) a ground configuration is one whose score cannot increase by
a finite spin flip, comparing just the edges affected by that flip. Write
\(\kappa_J\) for the conditional law of the pair in the stationary joint
law of disorder and one ground-state pair. We use Pei's stationary
one-sample theorem~\cite[Theorem~1]{stationary} at inverse temperature
\(\beta=\infty\). The Gaussian density is even and log-concave, so the
theorem gives uniqueness of this joint law and identifies the kernel with
any translation-covariant periodic metastate in the question. Indeed any
subsequential joint limit from the tori is stationary and obeys all the
finite-flip inequalities. Tightness follows from the fixed disorder
marginals and compactness of the spins, so the whole sequence converges
locally in law. Here and below we use centered representatives to realize
the torus bonds as a subset of one infinite Gaussian array, indexing a
bond by its initial vertex and positive coordinate direction.

Define
\begin{equation}\label{parameters}
  \theta(J)=\kappa_J(X_e=+1),\qquad
  m=2\E\min(\theta,1-\theta),\qquad p=\E[\theta(1-\theta)] .
\end{equation}
Thus \(m\) is twice the minimum prediction error for this product given
the entire disorder. Two conditionally independent draws disagree at \(e\)
with probability \(2p\). Both \(m\) and \(p\) vanish exactly when
\(\kappa_J\) is almost surely a point mass. In fact, uniqueness of the
stationary law gives symmetry under permutation of directions, so
determinacy at \(e\) implies simultaneous determinacy on every edge by
stationarity and countability. All products determine a pair. The event
of concentration on one pair is translation invariant and hence has
probability zero or one by ergodicity. This concerns pairs sampled by the
kernel. The set of all configurations satisfying the finite-flip
inequalities could in principle contain other pairs.

\subsection{An annulus with a growing untouched core}

Write \(B_s(x)=\{z\in\Z^d:\|z-x\|_\infty\le s\}\) and denote its internal
edges by \(E_s(x)\). Omit \(x\) at the origin. Put
\[
    b(L)=(\log L)^{\log_d 2},\qquad
    \A_{r,L}=E_{2L}\setminus E_r .
\]
Here \(\log\) without a subscript is natural. On the torus let
\(R_M(\eps,A)\) be the supremum of
\(\Prob\{X^M_e(J)\ne X^M_e(J')\}\) over all couplings with the prescribed
Gaussian marginals satisfying, almost surely,
\begin{equation}\label{budget}
  \|J-J'\|_2\le\eps,\qquad J_f=J'_f\quad(f\notin A).
\end{equation}
The norm is the square root of the sum of squared changes over all bonds.
Write \(R_M(\eps)\) when all bonds may change. The joint law can depend
on the optimizers and need not be Gaussian.

\begin{theorem}[Optimal reversal]\label{thm:sharp}
As \(M\to\infty\), take positive integers \(r,L\) and \(\eps>0\) with
\begin{equation}\label{scales}
 \begin{gathered}
    L\to\infty,\qquad L^{3d}=o(M),\qquad
    r\to\infty,\qquad r^d=o(b(L)),\\
    \eps\to0,\qquad \eps\sqrt{b(L)}\to\infty .
 \end{gathered}
\end{equation}
Then
\[
   R_M(\eps,\A_{r,L})\longrightarrow m,\qquad
   R_M(\eps)\longrightarrow m .
\]
Symmetric couplings suffice. Also
\[
   \lim_{\eps\downarrow0}\liminf_{M\to\infty} R_M(\eps)
   =\lim_{\eps\downarrow0}\limsup_{M\to\infty} R_M(\eps)=m .
\]
\end{theorem}

For example, take \(L=\lfloor M^{1/(4d)}\rfloor\),
\(r=\lfloor b(L)^{1/(2d)}\rfloor\) and \(\eps=b(L)^{-1/4}\).
The perturbation has to act across an increasing distance to affect the
fixed edge. There is also a consequence for the original, unperturbed
ground state. A cut is the set of edges between a set of vertices and
its complement, called its two shores.

\begin{corollary}[A cut through the fixed edge]\label{cor:cut}
Under~\eqref{scales}, for every \(\delta>0\) and all sufficiently large
\(M\), with probability at least \(m-\delta\) over \(J\) there is a cut
\(C\) through \(e\) with both shores connected and
\[
  \frac{\delta\sqrt{2\pi}}8
     \le \sum_{f\in C} J_f X_f^M(J)
     \le \eps\sqrt{|C\cap\A_{r,L}|}.
\]
\end{corollary}
The sum is half the excitation energy of flipping one shore. The cut
can extend beyond the annulus.

\subsection{Two samples and one change of disorder}

To describe a response to changing the couplings we keep the data for
reoptimizing inside any cube. A \emph{periodic excitation lift} is any
subsequential joint limit from the tori retaining, for every site cube
\(W\), the optimal exterior score as a function of the spins on its
outermost layer, normalized to zero at the all-plus pattern.
Section~\ref{sec:lift} gives the precise construction. In such a sample
we may optimize with \(X_f\) prescribed to be plus or minus. The
\emph{critical contour} \(\Gamma_f\) is the set of edges whose products
differ between those two optimizers, and the \emph{flexibility} \(F_f\)
is half the absolute difference of the two optimal scores. This gap
is computed in a finite cube with its exterior data and is consistent
under enlargement.

\begin{theorem}[Simultaneous reversal]\label{thm:pair}
Suppose \(p>0\). Draw two samples independently given \(J\) from the same
periodic excitation lift. Couple the law conditional on
\((X^1_e,X^2_e)=(+1,-1)\) to that conditional on \((-1,+1)\).
For \(1\le r\le L/8\) and \(\eps>0\) such a coupling exists in which,
except with probability at most
\begin{equation}\label{paircost}
   \frac{C_d}{p}\left[
       \left(\frac{r^d}{b(L)}\right)^{1/4}
       +\frac{1}{\eps\sqrt{b(L)}}\right],
\end{equation}
one common disorder change satisfies~\eqref{budget} with \(A=\A_{r,L}\)
and preserves each sample's exterior score arrays for every cube
containing \(B_{2L}\), including \(B_{2L}\) itself.

For almost every initial disagreeing pair in this lifted law there is
a sequence of such finite changes escaping every fixed box, of total
Euclidean norm tending to zero, reversing both products by reoptimization.
Both final flexibilities stay above a common positive constant that may
depend on the initial pair.
\end{theorem}

\begin{theorem}[Identical critical contours]\label{thm:sharing}
Suppose \(p>0\) and put \(u_0=p\sqrt{2\pi}/2\). In any periodic excitation
lift, for every nonempty open interval \(I\subset(0,u_0)\) and all
sufficiently large \(L\),
\begin{equation}\label{sharing}
  \E\!\left[\ind_{\{F_e\in I\}}\,
    \#\{f\in E_L: f\parallel e,\ \Gamma_f=\Gamma_e\}\right]
      \ge c_d p^2 |I|^2 b(L) .
\end{equation}
\end{theorem}

Equality here is on the whole lattice. Membership of \(f\) in
\(\Gamma_e\) alone would give a weaker requirement. We may take \(I\)
bounded away from zero and as narrow as desired before sending \(L\)
to infinity.

\subsection{Comparison with independent noise}

For \(t>0\) let \(T_t\) average over the Gaussian perturbation
\(e^{-t}J+\sqrt{1-e^{-2t}}\,Z\) at fixed \(J\), with \(Z\) an independent
copy. In Physics Commons submission
\href{https://github.com/OpenRSI-Foundation/physics-commons/issues/8938}{\#8938},
Feng-Yuan Kuang~\cite[Sections 2--3]{kuang} recovered every fixed-window
pattern probability in dimension three at \(t\to0\) with
\(t\log\log M\to\infty\). Kuang also obtained the support cardinality,
with all infinite sizes grouped together, by ordered limits of counts
of different sampled patterns. Our single-edge comparison uses the
noise scale in Pei's free-box link-overlap and prediction
estimates~\cite[Theorems 1 and 4]{link}.

\begin{theorem}[One edge under independent noise]\label{thm:noise}
If \(t=t_M\to0\) with \(t b(M)\to\infty\), then
\[
   \|T_t X^M_e-(2\theta-1)\|_{L^2}\longrightarrow0 .
\]
Two independent perturbations over \(J\) then give opposite products at
\(e\) with probability tending to \(2p\). At fixed \(t>0\),
\(T_t X^M_e\) converges in \(L^2\) to \(T_t(2\theta-1)\).
\end{theorem}

Kuang's single-edge convergence already implies the unrestricted ordered
limit in Theorem~\ref{thm:sharp} in dimension three by Lipschitz
duality, as explained in Section~\ref{sec:noise}. The challenge in
Theorem~\ref{thm:sharp} is to freeze the entire growing core and the
exterior while meeting a shrinking budget. The proof tests the difference
of two optimal scores against a Gaussian divergence. The tests can depend
arbitrarily on every frozen coordinate. Transport then matches opposite
orientations while preserving those coordinates exactly. A prediction
estimate on growing boxes allows us to reweight the match to attain the
optimal probability. For Theorem~\ref{thm:sharing} we instead differentiate
the switching thresholds. The two cross derivatives in the divergence
identity detect precisely when two edges have the same critical contour.

\section{A comparison allowing arbitrary dependence on nearby bonds}

Let \(W=[1,L]^d\cap\Z^d\), \(V=L^d\), with internal edge set \(E(W)\).
Write \(j\) for independent standard Gaussian couplings on \(E(W)\).
Allow initial data independent of \(j\), including two real functions
\(A_i\) of the spins on the outermost layer of \(W\), called the rim.
Set
\[
  H_i(j)=\max_{\sigma}\{j\cdot X(\sigma)+A_i(\sigma_{\rm rim})\},
  \qquad h=H_1-H_2 .
\]
Use \(X^i\) for the maximizing products. At fixed initial data we have
\begin{equation}\label{variance}
 \Var_j h\le \frac{C_d V}{b(L)},\qquad
 \partial_f h=D_f:=X_f^1-X_f^2\quad\text{almost everywhere}.
\end{equation}
For the first bound apply Pei~\cite[Corollary~6]{link} at a common
\emph{finite} inverse temperature \(\beta>0\) with the two deterministic
rim weights \(\exp(\beta A_i)\). Its bound is uniform in the weights
and in \(\beta\). At fixed volume each log partition function divided
by \(\beta\) differs from \(H_i\) by at most \(V\log 2/\beta\).
Taking \(\beta\to\infty\) now retains arbitrary real offsets. The
derivative follows because different slopes of the finite maxima tie
only on hyperplanes. We center \(h\) conditionally, writing
\(\bar h=h-\E_j h\), before averaging over initial data. This requires
no integrability of additive constants in the offsets. Constants \(C_d\)
and \(c_d\) below are positive and may change from line to line.

\begin{lemma}\label{lem:tests}
Take any set \(T\) of edges \(f=(x,x+\mathbf e_1)\) with \(x\) in
the middle half of \(W\). For \(1\le r\le L/8\) suppose \(|v_f|\le1\)
is measurable in \(j\) and the initial data and is \(K\)-Lipschitz in
the coordinates of \(E(W)\setminus E_r(x)\) for each fixed choice of
the other variables. All Lipschitz bounds use Euclidean distance. Then
\begin{equation}\label{test}
 \left|\sum_{f\in T}\E[D_f v_f]\right|
 \le C_d V\left[
       \left(\frac{r^d}{b(L)}\right)^{1/4}+\frac{K}{\sqrt{b(L)}}\right].
\end{equation}
\end{lemma}

\begin{proof}
Smooth \(v_f\) in \(j_f\) alone by replacing it with
\(\sqrt{1-\eta^2}\,j_f+\eta Z\) and averaging over a fresh standard
Gaussian \(Z\), where \(0<\eta\le1\). Call the result \(w_f\). It has
\(|\partial_f w_f|\le C/\eta\) by differentiation of the Gaussian
density and retains the far Lipschitz bound \(K\).

This smoothing is self-adjoint by exchangeability of the old and new
coordinates. Transferring it to \(D_f\) in the expectation costs at most
\(C\eta\). Indeed, given the other coordinates, each product \(X^i_f\)
is a step function with at most one switch, by maximizing separately
over its two possible values. For the old and new Gaussians \(G,G'\),
the midpoint is independent of the difference and has variance at least
\(1/2\). A crossing of a fixed threshold puts the midpoint within
\(|G-G'|/2\) of it. The probability is at most
\(C\E|G-G'|\le C\eta\).

Write \(Y_f=j_f w_f-\partial_f w_f\) and \(Y=\sum_{f\in T}Y_f\).
Gaussian integration by parts gives
\[
 \E_j Y=0,\qquad \E[\bar hY]=\sum_{f\in T}\E[D_f w_f],
 \qquad \E Y_f^2\le C\eta^{-2}.
\]
If the initial vertices of \(f,g\) are more than \(r+1\) apart in
sup norm, both cross coordinates are far. We then have
\begin{equation}\label{cross}
  \E[Y_fY_g]=\E[(\partial_g w_f)(\partial_f w_g)] .
\end{equation}
This is the cross term of the second-order Stein identity
\cite[Theorem~2.1, (2.3)]{bz}. For smooth functions it follows by moving
\(\partial_f^*=j_f-\partial_f\) across the inner product, commuting
\(\partial_f\) with \(\partial_g^*\), and moving \(\partial_g^*\) back.
Fixing all other variables, both functions are jointly Lipschitz in
these two coordinates. Convolution in the two coordinates proves the
identity by almost everywhere convergence of the bounded derivatives
and Gaussian integrability. This reasoning requires no derivative in
any other near coordinate.

The far gradient has squared norm at most \(K^2\) almost everywhere for
each \(f\). Hence \(2|ab|\le a^2+b^2\) bounds the total contribution of
the separated ordered pairs to \(\E Y^2\) by \(VK^2\). The remaining
\(O_d(Vr^d)\) pairs cost at most \(C/\eta^2\) each by Cauchy--Schwarz.
Using~\eqref{variance} gives
\[
 \frac1V\left|\sum_{f\in T}\E[D_f v_f]\right|
 \le C_d\left[\eta+
    \frac{r^{d/2}/\eta+K}{\sqrt{b(L)}}\right].
\]
Choose \(\eta=(r^d/b(L))^{1/4}\) if this is at most one. Otherwise the
trivial bound \(2V\) on the sum suffices.
\end{proof}

\section{Matching opposite orientations}

First take \(M\ge20L\). On two tori share the bonds \(j\) in \(E(W)\)
and independently complete the two exteriors with fresh Gaussian bonds.
Maximizing the score off \(E(W)\) at fixed rim spins supplies the two
offsets in~\eqref{variance}. At a central edge \(f=(x,x+\mathbf e_1)\)
let \(\mu_+\) and \(\mu_-\) be the restrictions of this experiment to
the two orientations \((+1,-1)\) and \((-1,+1)\) of \((X^1_f,X^2_f)\).
These are measures of equal mass by exchangeability. Group the variables as
\[
  y=(\text{both exterior bond arrays},j_{E_r(x)}),\qquad
  z=j_{E(W)\setminus E_r(x)} .
\]
For each fixed \(K\) there is one deterministic \(f\) such that for
\emph{all} measurable \(v(y,z)\) bounded by one and \(K\)-Lipschitz in
\(z\) alone,
\begin{equation}\label{dual}
 \left|\int v\,d(\mu_+-\mu_-)\right|
 \le C_d\left[\left(\frac{r^d}{b(L)}\right)^{1/4}
                 +\frac{K}{\sqrt{b(L)}}\right].
\end{equation}
Indeed the signed density relative to the experiment is \(D_f/2\).
For each of at least \(c_d V\) central edges take a separate test
approaching its supremum, with sign chosen for nonnegative expectation.
Lemma~\ref{lem:tests} bounds the sum and thus the smallest supremum.
Translate that edge back to \(e\). The shared box \(U=W-x\) then satisfies
\(B_r\subset U\subset B_{2L}\). Its choice may depend on \(M,L,r,K\).

Matching opposite labels within a prescribed distance is the
transport formulation used by Pydi and Jog~\cite[Definition~1 and
Theorem~2, (5)--(6)]{pj} for binary classification. Their perturbation
radius is half the distance budget between labels. Here the matching
must also preserve the continuous variable \(y\) exactly. We record
the argument so it applies equally to the countably many exterior
arrays used below.

\begin{lemma}\label{lem:transport}
Suppose \(y\) ranges over a Polish space and \(z\) over a Euclidean
space. If two finite measures of equal mass satisfy~\eqref{dual} with
\(K=1/\eps\), they admit a coupling \(\lambda\) with
\begin{equation}\label{loss}
 \lambda\{y\ne y'\ \text{or}\ \|z-z'\|_2>\eps\}
 \le \Delta,\qquad
 \Delta=C_d\left[\left(\frac{r^d}{b(L)}\right)^{1/4}
                +\frac{1}{\eps\sqrt{b(L)}}\right].
\end{equation}
Here \(\Delta\) is the right side of~\eqref{dual} at this \(K\).
\end{lemma}

\begin{proof}
Let \(\rho\) be a compatible complete metric on the space of \(y\).
For each positive integer \(n\), use the bounded metric
\[
  c_n=\min\{1,n\rho(y,y')+\|z-z'\|_2/\eps\}.
\]
A 1-Lipschitz test for this metric can be centered to have absolute
value at most one. It satisfies the required Lipschitz bound in \(z\).
Kantorovich--Rubinstein duality therefore gives a coupling of cost at
most \(\Delta\), without normalization of the masses.

To see the reduction to finite transportation duality, partition a
compact set carrying all but arbitrarily small mass for both measures
into finitely many sets of small \(c_n\)-diameter. Collapse each to a
representative and the exterior to one point. Finite dual tests extend
by the infimum of their values plus distance. The mean approximation
errors thus bound the increase in the dual supremum. Lifting a finite
coupling by the conditional measures on the cells costs at most the
same errors again by the triangle inequality. The errors tend to zero
and tightness with fixed marginals gives attainment.

All \(c_n\) induce the same topology. Pass to a weak subsequential
limit of the couplings as \(n\to\infty\). For each fixed \(k\) the
integral of the bounded continuous \(c_k\) in the limit is at most
\(\Delta\) by monotonicity. Send \(k\to\infty\) by monotone convergence.
The limiting cost is one on the failure set in~\eqref{loss}.
\end{proof}

\section{Sharpness on the torus}

To use this matching on one torus we need to know how much more the
shared box predicts than the untouched core. For a set \(A\) of torus
bonds containing \(e\), write
\[
 \theta_{M,A}=\Prob(X^M_e=+1\mid J_A),\qquad
 \theta_s=\E[\theta\mid J_{E_s}] .
\]

\begin{lemma}[Prediction on a growing box]\label{lem:prediction}
For \(s\ge2\) and \(s^{3d}\le M\),
\begin{equation}\label{predict}
 \|\theta_{M,E_s}-\theta_s\|_{L^2}^2
 \le C_d(s^{3d}/M)^{1/4}.
\end{equation}
\end{lemma}

\begin{proof}
We use the pinned comparison of Pei~\cite[Section~2]{link} and the
torus translation argument of Kuang~\cite[Section~2]{kuang}. Compare
two tori of sides \(M'\ge M\) and let \(g\) be the difference of their
conditional \emph{signed} product means given \(J_{E_s}\). Smooth all
these local coordinates with input correlation \(\sqrt{1-\eta^2}\),
\(0<\eta\le1\), and denote the result by \(w=S_\eta g\).
We have \(|w|\le2\) and \(\operatorname{Lip}(w)\le C/\eta\) by
differentiating the Gaussian kernel in any unit direction.

Take a common cube \(P\) of side \(R=\lfloor M/4\rfloor\) and translate
the test and its anchor to each \(x\) in the middle half. The local sets
lie strictly inside \(P\) for large \(M\), and bounded sizes can be
absorbed into \(C_d\). Under a change \(J_{ab}\mapsto\xi_a\xi_b J_{ab}\)
by vertex signs on \(P\), both conditional means transform by the sign
of the anchor. Indeed the integrated bonds have sign-invariant law and
the maximizers transform under the same gauge. Smoothing commutes
with signs, so this holds everywhere for \(w\) by continuity. For
\(K_f=J_f X_f\) we obtain
\[
   w_x(J) X_{x,x+\mathbf e_1}= w_x(K).
\]
Consequently for \(H(K)=\sum_x w_x(K)\),
\[
  D:=\operatorname{Lip}(H)\le C_d\eta^{-1}\sqrt{R^d s^d}
\]
by Cauchy--Schwarz, since each edge occurs in \(O_d(s^d)\) local sets.

For any fixed spins pinned on the exterior neighbors of \(P\), the
pinned optimizer's \(K\) on edges meeting \(P\) has Gaussian law
conditioned on the convex cone where all plus with plus pins is optimal.
Gauging each possible optimizing assignment to plus, including its pins,
maps its sector to this same cone and preserves Gaussian measure.
Thus \(H\) has a common mean for all pin choices. The centered
exponential moment at \(u\in\R\) is at most \(\exp(u^2D^2/2)\) by
Pei~\cite[Lemma~3 and Section~3]{stationary}, taking the fixed-volume
zero-temperature limit as in~\cite[Section~2]{link}. Specifically, at
finite \(\beta\) the gauged Gaussian density gains the factor
\(\exp(\beta\sum_f K_f)/Z_P^+(K)\) up to normalization, with \(Z_P^+\)
the plus-pinned partition function. Its negative logarithm has Hessian
at least the identity by convexity of \(\log Z_P^+\). The exponential
bound passes to the limit by boundedness of \(H\) and almost sure
uniqueness with pins.

An exponential union bound over both signs and
\(\exp(O_d(R^{d-1}))\) possible pins bounds the expected maximum
absolute deviation from this mean by \(C_d D R^{(d-1)/2}\). Each
torus optimizer restricts to the pinned optimizer for its own exterior.
Compare both to the same mean and divide by the number of anchors.
By translation invariance the difference of the averaged expectations is
\[
    \langle g,S_\eta g\rangle \le C_d\eta^{-1}\sqrt{s^d/M}.
\]

Changing any one local coupling leaves the anchor product constant on
each side of a single threshold. In fact, prescribing the product on
the changed edge makes the maximizing vector independent of that
coupling. Change the \(O_d(s^d)\) local coordinates one at a time and
apply the midpoint estimate in Lemma~\ref{lem:tests}. Conditional
averaging is an \(L^1\) contraction, so
\(\|g-S_\eta g\|_{L^1}\le C_d s^d\eta\). As \(|g|\le2\),
\[
   \|g\|_{L^2}^2\le C_d\left[\eta^{-1}\sqrt{s^d/M}+s^d\eta\right].
\]
Take \(\eta=(M s^d)^{-1/4}\). At fixed \(M,s\) send \(M'\to\infty\).
The second conditional mean converges weakly in \(L^2\) to
\(2\theta_s-1\), first against bounded continuous local tests by
stationary identification, then by density. Weak lower semicontinuity
gives~\eqref{predict}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
For the translated shared box \(U\) in Section~3, put
\(q=\theta_{M,E(U)}\) and \(q_r=\theta_{M,E_r}\). The two signs are
conditionally independent with probability \(q\) of plus given the shared
bonds. Since \(E_r\subset E(U)\subset E_{2L}\), nested orthogonal
projection gives
\begin{equation}\label{nest}
 \|q-q_r\|_{L^2}\le\|\theta_{M,E_{2L}}-q_r\|_{L^2}\to0,\qquad
 \|q_r-\theta\|_{L^2}\to0 .
\end{equation}
Indeed~\eqref{predict} applies at \(r\) and \(2L\) by~\eqref{scales},
and both infinite-volume projections tend to \(\theta\) by martingale
convergence. This estimate is uniform over the deterministic choice of
\(U\).

To see how much mass to transport, the orientation \((+1,-1)\) has
conditional mass \(q(1-q)\). To raise it to the smaller of the two
single-sign probabilities, the multiplier would be
\[
  w(q)=1/\max(q,1-q).
\]
The endpoints may have different \(q\)'s. Restrict the coupling
\(\lambda\) of Lemma~\ref{lem:transport} to successes in~\eqref{loss}
and multiply it by \(\min(w(q),w(q'))\), with primes denoting the second
endpoint. Project both endpoints onto their respective first torus to
obtain a measure \(\xi\) matching plus to minus. Its first marginal is
dominated by the projection of \(w(q)\mu_+\), of density
\[
    w(q)(1-q)\ind_{\{X_e^M=+1\}}\le \ind_{\{X_e^M=+1\}}
\]
relative to the original Gaussian law. The other endpoint gives the
factor \(w(q')q'\le1\) on the minus event. Thus \(\xi\) plus its transpose
has equal marginals dominated by the Gaussian law, because the signs are
disjoint. Fill the remainder on the diagonal. Every retained pair obeys
the budget, since the first torus has unchanged exterior and core and
\(E(U)\subset E_{2L}\).

On successes \(q_r=q'_r\). The multiplier \(w\) is bounded by two and
4-Lipschitz. Each marginal of \(\lambda\) is dominated by the original
two-torus law. Consequently the mass of \(\xi\) is at least
\[
  \int w(q)\,d\mu_+-2\Delta-8\E|q-q_r|
    =\E\min(q,1-q)-2\Delta-8\E|q-q_r| .
\]
Here the replacement of \(w(q)\) by the smaller multiplier costs at most
\(4(|q-q_r|+|q'-q'_r|)\) on a success. The reversal probability is twice
the retained mass, giving the lower bound by~\eqref{loss}
and~\eqref{nest}.

For the upper bound use a predictor \(a(J)\in\{-1,1\}\) of the edge
product whose plus set is a finite union of rational boxes in finitely
many coordinates. Under any coupling in~\eqref{budget}, its two
predictions can differ only if the first local input lies within
distance \(\eps\) of the boundary of that set. The Gaussian probability
of this neighborhood tends to zero as \(\eps\downarrow0\), uniformly
over couplings. A reversal thus costs at least one prediction error
unless the predictions differ. The one-sample error converges to its
stationary value by joint convergence and the null boundary. Taking the
infimum over these predictors gives the upper bound \(m\) even without
a support restriction, since their plus sets approximate
\(\{\theta\ge1/2\}\) in probability.

The same boundary estimate gives the iterated upper bound, first sending
\(M\to\infty\) and then \(\eps\downarrow0\). Every fixed positive budget
eventually admits the lower construction by monotonicity.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:cut}]
We use the connected-cut extraction of Pei~\cite[Section~5]{flip}.
On a reversal the edges with changed products form the cut separating
vertices where the two spin assignments agree from those where they
differ. Remove an inclusion-minimal nonempty subcut by symmetric
difference and repeat. Symmetric differences of cuts are cuts, so
this partitions the changed edges into disjoint minimal cuts. Each
has connected shores since a disconnected shore would give a smaller
cut by taking one component.

Take the member \(C\) containing \(e\). Flipping a shore is a competitor
in the opposite \(e\)-sector at \(J\). At \(J'\) the flip has nonnegative
cost and all products on \(C\) are opposite to their values at \(J\).
For the finite-torus half-gap \(F^M_e\) between the two sectors,
\[
 0<F^M_e\le\sum_{f\in C}J_f X_f^M(J)
 \le\sum_{f\in C}(J_f-J_f')X_f^M(J)
 \le\eps\sqrt{|C\cap\A_{r,L}|}.
\]
With \(J_e\) omitted, let the sector scores be \(H_+,H_-\).
Then \(F^M_e=|J_e-(H_--H_+)/2|\) and the threshold is independent
of \(J_e\). Hence
\begin{equation}\label{small}
  \Prob(F^M_e\le c)\le 2c/\sqrt{2\pi}\qquad(c>0).
\end{equation}
At \(c=\delta\sqrt{2\pi}/8\) this loses at most \(\delta/4\) in
probability. Theorem~\ref{thm:sharp} supplies a reversal with probability
at least \(m-\delta/2\) for large \(M\), and the cut assertion depends
only on \(J\).
\end{proof}

\section{Exterior excitation data and simultaneous reversal}\label{sec:lift}

We specify the lift used in Theorems~\ref{thm:pair} and~\ref{thm:sharing}.
The exterior energy and nested optimization construction follows the
excitation metastate of Arguin, Damron, Newman and
Stein~\cite[Definition~2.3, Lemma~2.4 and Proposition~2.5]{adns}
in the half-plane. See Arguin, Newman and Stein~\cite[Lemma~2.1]{ans}
for boxes and Pei~\cite[Sections 4--5]{atoms} for the periodic one-bond
construction. We give the construction for the
arrays needed here.

On a torus and for each fixed site cube \(W\), maximize the score over
edges off \(E(W)\) with each prescribed assignment on its rim. Subtract
the value for plus rim spins and record the resulting array \(A_W\).
Comparing with the same exterior spins bounds each entry in absolute
value by twice the sum of absolute couplings crossing the rim. These
arrays are tight. Take a subsequential joint limit of the couplings,
the optimizing product vector and the arrays on all cubes, in the
countable product topology. Each fixed collection eventually fits
away from the periodic seam. Torus symmetry gives stationarity of the
joint limit.

If \(W\) lies inside \(U\) with a separating layer, recover \(A_W\)
from \(A_U\) by maximizing over spins on \(U\setminus W\) using the
couplings on \(E(U)\setminus E(W)\) and the offset \(A_U\), retaining
the prescribed rim spins of \(W\), then renormalizing. This finite
maximization is continuous and passes to the limit. At each \(W\) the
couplings outside \(E(W)\), together with the arrays of \emph{all}
cubes containing \(W\), are jointly independent of the internal
couplings. This holds in finite volume and passes to the limit for
each finite collection.

Given those data, the optimizer on \(W\) maximizes the internal score
plus \(A_W\), since the finite optimization inequalities pass to the
limit. Distinct product vectors tie with probability zero by independence
and the internal density. This also gives uniqueness of the product
vector with any one or two internal products prescribed when feasible.
These assertions hold simultaneously on the countable collection of
cubes and prescriptions. Maximizing on a larger cube with the same
prescriptions gives the same restriction by nested optimization. The
normalizing constants cancel in differences of optimal scores. Thus we
obtain entire constrained product vectors and consistent gaps even for
infinite contours. For each edge \(f\), omitting \(J_f\) in the two
sector maxima gives its switching threshold \(C_f=(H_--H_+)/2\).
This is independent of \(J_f\), so \(F_f=|J_f-C_f|\) satisfies the
bound~\eqref{small} as well.

Now draw two copies independently conditional on all of \(J\). For one
copy, conditional on \(J\), the law of the exterior arrays at \(W\)
depends only on the outside couplings by the independence just proved.
Taking its conditional product preserves this property. In particular
both copies' exterior arrays together with the outside couplings are
independent of the internal bonds before optimization. The paired law
is stationary, and the two optimized pairs given \(J\) are independent
draws from \(\kappa_J\).

\begin{proof}[Proof of Theorem~\ref{thm:pair}]
Use \(y\) consisting of the bonds off \(E_{2L}\), both samples' arrays
indexed by cubes containing \(B_{2L}\), and the bonds on \(E_r\).
Take \(z=J_{\A_{r,L}}\). Together these determine all other arrays
by restriction from still larger cubes. This time both samples share
the full disorder.

Apply Lemma~\ref{lem:tests} in \(W\) with the paired exterior data
at \(W\) as initial data. For a test \(v(y,z)\) translate its anchor
to every central \(f=(x,x+\mathbf e_1)\), using \(B_{2L}(x)\) in place
of \(B_{2L}\). Every such box contains \(W\). Hence the exterior data
at \(W\) fix all the translated exterior arrays, all the translated
outside bonds and the part of each translated \(z\) off \(E(W)\).
Freezing \(j_{E_r(x)}\) then fixes the rest of the translated \(y\).
The remaining test is \(K\)-Lipschitz in the required coordinates.
The same two offsets apply for all \(f\), and stationarity makes all
summands equal. Dividing by the number of central edges gives~\eqref{dual}
at the specified root, with \(\mu_\pm\) now the two orientation
restrictions of this paired law.

The space of \(y\) is a countable product of Euclidean spaces.
Lemma~\ref{lem:transport} applies and each orientation has mass \(p\).
Dividing the exceptional mass by \(p\) gives~\eqref{paircost}. On
success each copy reoptimizes with its own unchanged exterior arrays,
which produces the other endpoint's products for that copy.

Choose a sequence with \(r\to\infty\), \(\eps\to0\) and summable bounds
in~\eqref{paircost}, taking \(L\) sufficiently large at each step.
Disintegrate over the same initial conditional law to draw partners for
all steps. Almost surely all but finitely many succeed. For \(c>0\)
the conditional final law gives probability at most
\(4c/(p\sqrt{2\pi})\) that either final flexibility is at most \(c\),
by~\eqref{small}. By Fatou's lemma the same bound applies to the event
that every sufficiently late partner either fails or has such a small
margin. Let \(c\downarrow0\) along a countable sequence. Almost surely
some \(c>0\) gives infinitely many successes with both margins above
\(c\). Disintegration gives existence for almost every initial point,
and exchange of samples covers the other initial order.

For clarity, on a success let \(S_i\) be the edges whose products
change for sample \(i\), and \(\delta J=J'-J\). At the initial
disorder the final optimizer competes in the opposite sector. At the
final disorder the initial optimizer does so. Adding these comparisons
in \(B_{2L}\) cancels the exterior scores, giving
\[
 F_e^i+(F_e^i)'
 \le -\sum_{g\in S_i\cap\operatorname{supp}(\delta J)}
                 \delta J_g X_g^i
 \le \eps\sqrt{|S_i\cap\operatorname{supp}(\delta J)|}.
\]
Thus the number of changed products on the perturbation support must
diverge along the sequence. Only finite sums enter this comparison.
\end{proof}

\section{Counting edges with identical contours}

\begin{proof}[Proof of Theorem~\ref{thm:sharing}]
Use the paired lift in \(W\), and write \(C_f^i\) for the threshold
of sample \(i\). With its exterior fixed, \(C_f^i\) is a globally
Lipschitz function of the other internal couplings, since it is half
the difference of two finite maxima of affine functions. The constant
may depend on \(W\). For \(g\ne f\), almost everywhere,
\begin{equation}\label{derivative}
 \partial_g C_f^i=-X_f^i X_g^i\ind_{\{g\in\Gamma_f^i\}} .
\end{equation}
Indeed, differentiate \((H_--H_+)/2\) in \(j_g\). The result is zero
when the two constrained products agree at \(g\). If they differ, the
current one is the plus-sector product for \(X_f^i=+1\) and the
minus-sector product for \(X_f^i=-1\), giving the indicated sign.
This is the signed-threshold form of the flexibility derivative in
Arguin, Newman and Stein~\cite[Lemma~2.6, (29)]{ans}. Their flexibility
is twice ours.

The second ingredient is mutual membership, as in Newman and
Stein~\cite[Lemma~2.5(b), pp.~7--8]{ns22} for finite volumes. See
also their description of Type~1 bonds in~\cite[Section~2,
Lemma~2.1 and following discussion]{ns26} and the equivalence
in~\cite[Lemma~2.2(b)]{nss}. For excitation metastates compare the
two-edge diagram in~\cite[Proposition~2.7 and Remark~2.8]{adns} and
Pei~\cite[Theorem~D]{atoms}.
We give the argument for the lift. In one sample, if
\(g\in\Gamma_f\), then the optimizer opposite at \(f\) competes for
the opposite product at \(g\), so \(F_g\le F_f\). With both memberships
we have equality, and uniqueness of the constrained maximum makes the
two opposite optimizers coincide on a cube containing both edges.
This holds simultaneously on all larger cubes. The entire contours
are therefore equal. Conversely equality implies both memberships
since every root belongs to its own contour.

Fix \(I\) as in the theorem and take a smooth nondecreasing function
\(H\) on \([0,\infty)\), zero near zero and one on \([u_0,\infty)\),
with derivative supported in \(I\). Choose \(H'\) as a nonnegative
smooth bump of integral one in the middle half of \(I\), so
\(D=\|H'\|_\infty\le C/|I|\). Extend \(H\) oddly by
\(G(t)=\operatorname{sgn}(t)H(|t|)\). For all first-direction edges
with central tails, forming a set \(T\), use
\[
 v_f^i=G(j_f-C_f^i),\qquad
 Y^i=\sum_{f\in T}(j_f v_f^i-\partial_f v_f^i).
\]
The diagonal contributions to \(\E[(Y^i)^2]\) are bounded by
\(C(1+D^2)\) per edge. For distinct \(f,g\) the functions are
Lipschitz at fixed exterior, so~\eqref{cross} applies. By
\eqref{derivative} the contribution is precisely
\begin{align}
 \E[(\partial_g v_f^i)(\partial_f v_g^i)]
  &=\E\!\left[H'(F_f^i)H'(F_g^i)
     \ind_{\{\Gamma_f^i=\Gamma_g^i\}}\right]. \label{same}
\end{align}
The signs cancel and both derivatives belong to the same sample.

The pairing with the energy difference uses both samples. Since
\(v_f^1=X_f^1 H(F_f^1)\),
\[
 \E[\bar hY^1]
   =\sum_{f\in T}\E[D_f v_f^1]
   =2\sum_{f\in T}\E[\ind_{\{X_f^1\ne X_f^2\}} H(F_f^1)]
   \ge 2p|T| .
\]
Indeed each disagreement has probability \(2p\), and
\(\Prob(F_f^1\le u_0)\le p\) by~\eqref{small}. Write \(N_L(I)\)
for the expectation on the left of~\eqref{sharing}. Translating any
\(f\in T\) to \(e\) sends all its partners in \(T\) into \(E_L\).
Stationarity,~\eqref{same}, Cauchy--Schwarz and~\eqref{variance}
therefore give
\[
  4p^2 |T|^2
  \le \frac{C_d V}{b(L)}\,|T|
       \left[C(1+D^2)+D^2 N_L(I)\right].
\]
Since \(|T|\ge c_d V\), for fixed \(p,I\) the diagonal term is absorbed
for large \(L\), leaving \(N_L(I)\ge c_d p^2 b(L)/D^2\).
The choice of \(D\) proves~\eqref{sharing}.
\end{proof}

\section{What independent Gaussian noise recovers}\label{sec:noise}

\begin{proof}[Proof of Theorem~\ref{thm:noise}]
Use the two independently completed tori of Section~3 with
\(L=\lfloor M^{1/(4d)}\rfloor\). For each central first-direction
edge \(f\) let
\[
   a_f=\E[X_f^1\mid j],\qquad Z_f=X_f^1-a_f,\qquad v_f=T_{2t}Z_f .
\]
The operator acts on the whole first torus. For \(0<t\le1\) we have
\(|v_f|\le2\) and \(\operatorname{Lip}(v_f)\le C/\sqrt t\) by Gaussian
differentiation. Thus we can integrate by parts in all internal
coordinates without preliminary smoothing. For
\(Y=\sum_{f\in T}(j_f v_f-\partial_f v_f)\), the identity~\eqref{cross}
and its diagonal version give
\[
 \E Y^2=\sum_{f\in T}\E v_f^2+
        \sum_{f,g\in T}\E[(\partial_g v_f)(\partial_f v_g)]
        \le C_d V/t .
\]
Indeed \(\partial_f\partial_f^*-\partial_f^*\partial_f=1\) supplies the
extra diagonal term, and the derivative sum is bounded above by the sum
of the squared gradient norms. Given the first torus, the second product
has conditional mean \(a_f\) by independent completion. Hence by
self-adjointness and the semigroup property,
\[
 \sum_{f\in T}\|T_t Z_f\|_{L^2}^2
   =\sum_{f\in T}\E[Z_f v_f]
   =\sum_{f\in T}\E[D_f v_f]
   =\E[\bar hY]\le C_d V/\sqrt{t b(L)} .
\]
Choose a deterministic \(f\) with squared norm at most
\(C_d/\sqrt{t b(L)}\) and translate it to \(e\). The translated \(a_f\)
converges in \(L^2\) to \(2\theta-1\) by~\eqref{nest}, using any
admissible growing inner radius. Since \(b(L)\) is comparable to \(b(M)\),
contraction yields
\(\|T_t X^M_e-T_t(2\theta-1)\|_{L^2}\to0\) in both stated regimes
for \(t\le1\). Further contraction covers fixed \(t>1\). We may extend
the torus inputs by independent unused coordinates. On the infinite
Gaussian product \(T_t\) tends strongly to the identity as \(t\downarrow0\)
by density of bounded continuous cylinder functions. This proves the
moving-time assertion.

Conditionally independent noisy copies now disagree with probability
averaging to
\[
   \tfrac12\left(1-\E[(T_t X^M_e)^2]\right)
   \longrightarrow \tfrac12\left(1-\E[(2\theta-1)^2]\right)=2p .
\]
At fixed \(M\) the same probability tends to zero as \(t\downarrow0\).
\end{proof}

\paragraph{Why the unrestricted ordered limit follows from earlier work.}
In dimension three use just Kuang's single-edge convergence
\cite[Section~3]{kuang} along his noise sequence.
Write \(X=X_e^M\). By gauging one endpoint, each sign has probability
\(1/2\). Couple the Gaussian laws conditioned on the two signs and use
the bounded metric \(\min(1,\|J-J'\|_2/\eps)\). Its optimal mean cost
bounds the failure mass for the distance constraint from above. By
duality the cost is
\[
  \sup_{0\le v\le1,\ \operatorname{Lip}(v)\le1/\eps} 2\E[Xv]
   \le 2\E[(T_t X)_+]+2\sqrt t/\eps .
\]
Indeed \(\|v-T_t v\|_{L^2}^2\le t\E\|\nabla v\|_2^2\) by Gaussian
Hermite expansion, since \((1-e^{-kt})^2\le kt\) in degree \(k\).
Transfer the smoothing by self-adjointness. At fixed \(\eps\) the
limiting upper bound on the cost is \(2\E[(2\theta-1)_+]=\E|2\theta-1|\),
using the zero signed mean. Retain successes, average the retained
measure with its transpose and complete the Gaussian law on the diagonal.
This gives \(\liminf_M R_M(\eps)\ge1-\E|2\theta-1|=m\).
The predictor bound from Theorem~\ref{thm:sharp} supplies the other
direction after \(\eps\downarrow0\). This calculation smooths all
coordinates. Exact preservation of the growing core and the exterior
in our construction relies on~\eqref{test}.

\section{The remaining question}

The two limiting probabilities obey \(2p\le m\le4p\) by the pointwise
bounds on \(\theta(1-\theta)\). Thus either experiment detects whether
the stationary kernel is concentrated on a pair. The same criterion
appears in Pei's free-box rotation theorem~\cite[Theorem~4]{rotation},
whose extra slope variance \(d-q(1)\) is \(d(1-\E[(2\theta-1)^2])=4dp\)
in our notation. The optimal coupling
preserves the Gaussian marginal with a hard bound on the total change.
Independent noise tests the conditional mean of the product.

A positive lower bound for the optimal annular reversal probability
along a subsequence of~\eqref{scales} would imply multiplicity. In the
other direction, a bound \(o(b(L))\) along unbounded sizes on the
expectation in~\eqref{sharing}, for intervals arbitrarily close to
zero, would force concentration on one pair. A divergent expectation
allows rare large finite classes and gives no positive probability of
an infinite contour by itself. The results leave the sign of \(p\)
and the support cardinality in the three-dimensional periodic problem
unresolved.

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}